\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=28mm,top=25mm,bottom=27mm]{geometry}
\usepackage{enumitem,xcolor}
\definecolor{ink}{RGB}{18,65,105}
\usepackage[colorlinks,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={The birational section conjecture over the rational numbers},
  pdfauthor={Xuyang Peng}}
\setlist[enumerate]{leftmargin=*,itemsep=2pt,topsep=4pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Qb}{\overline{\mathbb Q}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Fb}{\overline F}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\cO}{\mathcal O}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cL}{\mathcal L}
\newcommand{\ssim}{\mathrm{ss}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Gr}{\mathcal G}
\newcommand{\GalQ}{G_{\Q}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\disc}{disc}
\title{The birational section conjecture\\over the rational numbers}
\author{Xuyang Peng}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We prove that for every smooth projective geometrically connected
curve $X/\Q$, each continuous section of $G_{\Q(X)}\to G_{\Q}$
stabilizes a unique place above a rational point of $X$.
We reduce the problem to showing that the local points of a section
on the projective line belong to the finite adelic points of a
single norm-one torus. We construct two such tori using CM divisors
on a rational quotient of the Shimura curve of discriminant six.
Compactness gives finite ramification for a two-dimensional
representation, and the absence of real points on the covering conic
gives oddness. Modularity supplies an abelian variety whose geometric
endomorphism algebra guides the choice of divisor. A uniform bound
on the conductor of a central order shows that the local points
reduce into this divisor at only finitely many primes.
Serre--Tate theory shows that they lie off the divisor at every
prime, including the exceptional ones.
\end{abstract}

\section{Introduction}\label{sec:intro}

Write $G_k=\Gal(\bar k/k)$ in characteristic zero.
Let $X$ be a smooth projective geometrically connected curve over $\Q$
and $F=\Q(X)$. The inclusion of constants gives an exact sequence
\begin{equation}\label{eq:sequence}
  1\longrightarrow G_{\Qb(X)}\longrightarrow G_F
    \xrightarrow{\ \mathrm{res}\ }\GalQ\longrightarrow 1.
\end{equation}
We fix an algebraic closure $\Fb$ of $F$ and take $\Qb$ inside it.
A \emph{birational section} is a continuous homomorphism
$s\colon\GalQ\to G_F$ with $\mathrm{res}\circ s=\id$.
For $x\in X(\Q)$ the valuation $\ord_x$ has prolongations to $\Fb$.
The stabilizer $D_{\tilde x}$ of any such prolongation $\tilde x$ is a
decomposition group. Its projection to $\GalQ$ splits, so every
rational point supplies birational sections.

\begin{theorem}\label{thm:main}
For every birational section $s$ there is a unique $x\in X(\Q)$
and a unique prolongation $\tilde x$ of $\ord_x$ to $\Fb$ such that
\[
                      s(\GalQ)\subset D_{\tilde x}.
\]
\end{theorem}

Valuations are identified by their valuation rings. Uniqueness of the
prolongation in the theorem refers to the given homomorphism $s$.
Conjugation by $G_{\Qb(X)}$ transports the prolongation and leaves $x$
unchanged.

This proves the birational section conjecture over $\Q$.
In particular, \eqref{eq:sequence} splits if and only if $X(\Q)$ is
nonempty. For a smooth open curve $U\subset X$, every section of
$\pi_1(U)\to\GalQ$ admitting a birational lift is a point section
or is cuspidal at a rational point of $X\setminus U$. Indeed, project
$D_{\tilde x}$ to $\pi_1(U)$. If $x\in U$, inertia maps trivially and
the section is that of $x$. For $x\notin U$ the image lies in the
cusp decomposition group. These assertions
concern all genera, including $X=\PP^1$, where the proper \'etale
fundamental group sees only the constants.

\subsection{The local problem}

For a birational section over a number field, each finite place
determines a local point on the smooth projective model
\cite{Koe,Hos,Sti}. For $Y=\PP^1_{\Q}$ denote the points by
$x_p\in Y(\Q_p)$. The problem is to show that $(x_p)_p$ is diagonal.
We reduce this to two avoidance statements for a single divisor.

\begin{theorem}\label{thm:avoid}
There are two closed points $D_1,D_2$ of $Y$ with respective residue fields
\[
 K_1=\Q(\sqrt{-19}),\qquad K_2=\Q(\sqrt{-43})
\]
such that for every birational section of $\Q(Y)/\Q$ one can choose
$D\in\{D_1,D_2\}$ satisfying both conditions
\begin{align}
 x_p&\notin D(\Q_p) &&\text{for every prime }p, \label{eq:exact}\\
 \bar x_p&\notin \bar D(\F_p) &&\text{for all but finitely many primes }p.
 \label{eq:mod}
\end{align}
Here $\bar x_p$ is reduction on the projective line and $\bar D$ is
the fiber of the closure of $D$.
\end{theorem}

The order of the choices matters. The same pair of divisors works for
all sections, and one member of the pair works at all primes for a
given section. The complement of either divisor is a norm-one torus.
Condition~\eqref{eq:exact} gives actual local values of a torus coordinate.
Condition~\eqref{eq:mod} makes their valuations finitely supported.
Over an imaginary quadratic field the units form a finite group, and
the Kummer class of the coordinate then recovers one rational point.
Section~\ref{sec:diagonal} gives the entire deduction of
Theorem~\ref{thm:main} from Theorem~\ref{thm:avoid}.

\subsection{The finite ramification problem}

Koenigsmann proved the birational assertion over $p$-adic local
fields \cite{Koe}. Over $\Q$ and imaginary quadratic fields,
Hoshi \cite[Theorem B(4)]{Hos} reduced the conjecture to two
conditions on every birational section of the line. There must
be three distinct rational points avoided by all its finite local
points. Moreover, the projection of the section to
$\PP^1\setminus\{0,1,\infty\}$ must be cuspidal or give a
finitely ramified Legendre representation for some $\ell$.

For hyperbolic curves over totally real or imaginary quadratic fields, Stix
\cite[Theorem A]{Sti} proved rationality of noncuspidal birationally
adelic sections. Over any number field, the local points of a
noncuspidal birationally liftable section on a hyperbolic curve are
integral on a set of places of Dirichlet density one
\cite[Theorem B]{Sti}. An infinite exceptional set of density zero
can still obstruct the use of modularity. In another direction,
over fields finitely generated over $\Q$, Bresciani
\cite[Theorem A]{Bre} proved geometricity or cuspidality for
\'etale sections admitting a birational lift after adjoining an
indeterminate.

Steklov \cite[Theorems A and B]{Ste} gives a precise criterion over
$\Q$. Pull back the Tate module of the Legendre family
$y^2=x(x-1)(x-t)$ along a nonconstant rational function on the
curve and then along the section. The section is geometric if and
only if, for some $\ell\geq 5$, the residual representation is
reducible or the rational representation is irreducible and ramified
at only finitely many primes. In the irreducible case Steklov uses
modularity to produce an elliptic curve. His recognition of ordinary
$j=0$ reduction from integral Tate modules leads to the torus obtained
by deleting the two parameters with $j=0$
\cite[Propositions 3.8, 3.10 and Lemmas 3.15, 4.1]{Ste}. We use this
sequence of ideas. The question is how to obtain finite ramification
for an arbitrary section while retaining a way to detect proximity
to two conjugate points.

A nonconstant $j$-invariant on a projective curve has a pole.
For the Legendre family the poles occur precisely at $0,1,\infty$.
Thus the questions of ramification of the pulled-back representation
and integrality of the local parameters are intertwined.
To keep the parameter curve proper and retain a two-dimensional
representation, we use abelian surfaces with quaternionic multiplication.
Two features of the same Atkin--Lehner quotient are essential.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The Shimura curve $S$ of discriminant $6$ is a conic without
real points, and $S/\langle w_2\rangle=Y$ is a rational line.
The generic surface gives a projective representation over $\Q(Y)$.
A section gives a linear lift over $\Q$ by Tate's theorem.
The equation of the conic makes complex conjugation interchange the two
lifts to $S$. The degree of the isogeny between them forces oddness.
After a finite extension the representation occurs in an abelian
scheme on a proper level curve. This gives finite ramification
before we apply Pan's modularity theorem.
\item On $Y$ there are degree-two divisors of complex multiplication
(CM) points whose residue field is exactly the CM field.
Away from finitely many primes, a rational reduction on such
a divisor forces the prime to split, hence forces ordinary reduction.
Two divisors suffice because the center of the geometric endomorphism
algebra of the abelian variety supplied by modularity has dimension
at most two.
\end{enumerate}

The elliptic criterion in \cite[Lemma 3.15]{Ste} recognizes a special
isomorphism class from a maximal order. For the higher-dimensional
varieties here, the reduction can have noncommutative endomorphism
algebra and the modular comparison is initially only rational and
up to semisimplification. Our substitute for recognizing an
isomorphism class is to bound the conductor of an order in the
\emph{center}. In
Section~\ref{sec:global} we remove semisimplification in the case
where a comparison is needed and bound the change of lattices
uniformly in $\ell$. In Section~\ref{sec:orders} we show that a
fixed order in the center of infinitely many reductions gives a
field in the center in characteristic zero. This proves
\eqref{eq:mod} in Section~\ref{sec:reduce}. For \eqref{eq:exact},
even a single exceptional place matters. Section~\ref{sec:exact}
uses the representation at the residue characteristic and
Serre--Tate deformation theory there.

\tableofcontents

\section{From a torus to a valuation}\label{sec:diagonal}

\subsection{Local points and change of curve}

Let $k$ be a number field, $Z/k$ a smooth projective geometrically
connected curve and $s$ a birational section. We use the local result
in the form of Hoshi \cite[Lemmas 2.4, 2.7, 2.8 and Proposition 2.9]{Hos},
with all finite groups allowed. See also Stix
\cite[\S2.2 and Proposition 1]{Sti}. At a finite place $v$ there is
a unique $z_v\in Z(k_v)$ with the following property. For every
nonempty open $U\subset Z$, project $s$ to $\pi_1(U)$ and localize
at $v$. The resulting section of $\pi_1(U_{k_v})\to G_{k_v}$ has
image in a decomposition group at $z_v$. In particular on any open
containing $z_v$ it is the point section up to geometric conjugacy.
Here localization uses the fiber product
$\pi_1(U)\times_{G_k}G_{k_v}$, by invariance of the geometric
fundamental group under algebraically closed extension in characteristic
zero.

Two consequences will be used repeatedly. First, for an abelian scheme
$\cA/Z$ the pullback by the section of its Tate module satisfies
\begin{equation}\label{eq:point}
   (s^*T_\ell\cA)|_{G_{k_v}}\simeq T_\ell(\cA_{z_v})
                 \qquad\text{for every prime }\ell .
\end{equation}
Indeed, $\cA[\ell^n]$ is finite \'etale over $Z$ for every $n$.
The point $z_v$ works simultaneously for all $\ell$, including
the residue characteristic of $v$.

Second, the points commute with finite extensions of constants and
finite maps of curves along which the section lifts. For clarity,
under a finite extension $k'/k$ the restriction to $G_{k'}$ fixes
$k'(Z)$ and defines the base-changed birational section. At $v'|v$
its point is the image of $z_v$ in $Z(k'_{v'})$. One sees this by
restricting the localized section on a hyperbolic open of $Z$ and
using uniqueness of the support there
\cite[Lemmas 2.7 and 2.8(iii)]{Hos}.

For a finite map $h\colon Z'\to Z$, take a hyperbolic open $U$ in
the complement of the branch values and put $U'=h^{-1}(U)$.
If $z'_v$ supports the lifted section, its decomposition group in
$\pi_1(U'_{k_v})$ maps into a decomposition group at $h(z'_v)$
in $\pi_1(U_{k_v})$. This holds also at a puncture, by restriction
of a prolongation of the valuation. The section downstairs is
therefore supported at $h(z'_v)$, whence $h(z'_v)=z_v$ by the same
uniqueness. This argument localizes the sections on opens and works
even when $z_v$ is a branch value.

\subsection{One quadratic divisor}

The following is the rank-one torus argument of Stix
\cite[Propositions 2 and 3]{Sti} in the case we need.

\begin{lemma}\label{lem:kummer}
Let $D$ be a quadratic closed point of $Y$ with imaginary quadratic
residue field $K$ of class number one. If the local points of a
birational section satisfy \eqref{eq:exact} and \eqref{eq:mod} for
$D$, then there is $x\in Y(\Q)$ with $x_p=x$ for every $p$.
\end{lemma}
\begin{proof}
Choose a rational affine coordinate $z$ and write $D_K$ on $Y_K$
as the pair $\alpha,\bar\alpha$. The function
\[
                   t=\frac{z-\alpha}{z-\bar\alpha}
\]
is an isomorphism $(Y\setminus D)_K\to\Gm$ taking $\infty$ to $1$.
Conjugation inverts $t$, so over $\Q$ it identifies $Y\setminus D$
with the kernel of the norm $\Res_{K/\Q}\Gm\to\Gm$.

Restrict the section to $G_K$ and pull back the covers given by
$n$-th roots of $t$. Kummer theory gives a compatible family
\[
       \xi=(\xi_n)_n\in\varprojlim_n K^\times/(K^\times)^n .
\]
At each $w|p$ its localization is the family of classes of
$t(x_p)\in K_w^\times$, by \eqref{eq:exact} and the local point
property. The isomorphism given by $t$ spreads out away from finitely
many primes, so \eqref{eq:mod} gives
$\ord_w t(x_p)=0$ for almost every $w$.

The integers $\ord_w t(x_p)$ are thus the valuations of a single
$a\in K^\times$ by the class number hypothesis. For each $n$, a
representative of $\xi_n/a$ has divisor divisible by $n$.
The divisor divided by $n$ is again principal, so this class lies in
\[
 \cO_K^\times/(\cO_K^\times)^n\ \lhook\joinrel\longrightarrow\
 K^\times/(K^\times)^n.
\]
The injection follows by taking valuations of any proposed $n$-th
root. Thus the unit classes are compatible. Since $\cO_K^\times$
is finite, their inverse limit is an actual unit. We obtain
$t_0\in K^\times$ representing $\xi$.

The intersection of all power subgroups of $K_w^\times$ is trivial,
by the valuation and the structure of the unit group of a local
field. Hence $t(x_p)=t_0$ in $K_w$ for every $w|p$. Together the
places over $p$ give equality in $K\otimes_{\Q}\Q_p$, so
$t_0\bar t_0=1$. Inverting the torus isomorphism proves the lemma.
\end{proof}

\subsection{Recovering the decomposition group}

\begin{proof}[Proof of Theorem~\ref{thm:main} assuming Theorem~\ref{thm:avoid}]
Both fields in Theorem~\ref{thm:avoid} have class number one
(see Section~\ref{sec:conic}). Thus every birational section on the
line has diagonal local points by Lemma~\ref{lem:kummer}.

This conclusion passes to every $Z/\Q$ as above. For each nonconstant
$h\in\Q(Z)$ the finite map $h\colon Z\to Y$ gives a section on $Y$
by the inclusion $G_{\Q(Z)}\subset G_{\Q(h)}$. Consequently
$h(z_p)$ is one rational value, independent of $p$. Embed $Z$
in projective space over $\Q$ and take a coordinate chart containing
$z_2$. Every coordinate ratio on this chart is either constant over
$\Q$ or one of the functions just considered. Its value at $z_2$
is rational. Thus $z_2$ comes from some $z\in Z(\Q)$. Every $z_p$
lies in the same chart, since at a point outside the chart at least
one of these ratios has a pole. The ratios now give $z_p=z$ for all $p$.

Apply this argument to the finite intermediate fields
\[
           F\subseteq F'\subseteq J:=\Fb^{s(\GalQ)} .
\]
The constants of $F'$ are $\Q$ because $s$ splits restriction. Its
smooth projective model inherits the section and hence a rational
point. The points are compatible under all transition maps by local
functoriality. The union of their local rings is a valuation ring of
$J$ with residue field $\Q$, lying over the point $x$ obtained for $F$.

Now $\Fb=J\Qb$, since the subgroup fixing the compositum is the
kernel of restriction to constants on $s(\GalQ)$. For a number field
$k\subset\Qb$ any prolongation to $Jk$ is trivial on $k$, so its
residue degree is at least $[k:\Q]$. As $[Jk:J]\leq[k:\Q]$,
the fundamental inequality for valuations leaves room for just one
prolongation. Taking the union gives a unique prolongation to $\Fb$,
necessarily stabilized by $s(\GalQ)$.

Conversely any such stabilized valuation has residue field $\Qb$,
since it prolongs a rational place through an algebraic extension.
On that residue field $s(\GalQ)$ acts through its given action on
constants. Its restrictions to all $F'$ therefore have rational
residue field. The resulting point on each model supports the
section locally, so local uniqueness identifies it with the point
constructed above. This determines the valuation on $J$ and hence
on $\Fb$.
\end{proof}

For the converse existence assertion in the introduction, take a
uniformizer $u$ at a rational point. Embed the function field in
$\Q((u))$ and take its algebraic closure inside the Puiseux field
$\bigcup_n\Qb((u^{1/n}))$, which is algebraically closed in
characteristic zero. The coefficientwise action of $\GalQ$ gives a
section preserving the valuation. It is continuous since each
algebraic element has finite orbit and its stabilizer is closed
by coefficientwise equality.

\section{A conic and two quadratic CM divisors}\label{sec:conic}

Let $H$ be the indefinite quaternion division algebra over $\Q$ of
discriminant $6$, and let $\cO$ be a maximal order. We write
$S=X_0(6,1)$ for the Shimura curve with discriminant listed first
and Eichler level one. We use its canonical model over $\Q$.
The explicit description of Baba and Granath
\cite[Theorem 3.10 and Corollary 3.11]{BG} gives
\begin{equation}\label{eq:conic}
 \begin{split}
 S&:\quad X_0^2+3X_1^2+X_2^2=0,\\
 w_2[X_0:X_1:X_2]&=[X_0:-X_1:X_2],\\
 q\colon S\longrightarrow S/\langle w_2\rangle=Y,\qquad
 [X_0:X_1:X_2]&\longmapsto [X_0:X_2].
 \end{split}
\end{equation}
In particular this is a double cover of a rational line, and the
source has no point over any ordered field. Both properties will
enter the proof.

\subsection{The surfaces and the involution}

We need the moduli interpretation over $\Q$ as well as the
uniformization over $\C$. The canonical model $S/\Q$ is the coarse
moduli space of pairs $(A,i)$ consisting of an abelian surface with
a specified action $i\colon\cO\hookrightarrow\End(A)$
\cite[Remark 43.8.5]{Voi}. In the polarized description of
\cite[\S2.1]{BG}, fix $\mu\in\cO$ with $\mu^2=-6$. Over $\C$
there is a unique principal polarization for which Rosati induces
$a\mapsto\mu^{-1}\bar a\mu$ on $H$, where the bar is quaternionic
conjugation \cite[Theorem 43.6.14 and Remark 43.6.29]{Voi}.
Thus the descriptions give the same geometric points.

In particular, if $P$ represents $(A,i)$, then $\sigma P$ represents
$({}^\sigma A,{}^\sigma i)$, with
$({}^\sigma i)(a)={}^\sigma(i(a))$ for each $a\in\cO$. This follows
from the coarse moduli map over $\Q$. It allows us to apply the
lattice calculation below to the specified actions on conjugate
surfaces.

For a universal family, add a full $\cO$-linear level-$5$ structure
$(\cO/5\cO)\simeq A[5]$, with the source viewed as a constant group
scheme. This gives a smooth projective fine moduli curve finite over
$S$ \cite[arXiv version, Definitions 3.4--3.5 and Remark 3.6]{Mas},
where we take $N^+=1$, $pN^-=6$, $M=5$. We allow a connected
component after extending constants. The universal abelian scheme
exists everywhere on the level curve, including over the elliptic
points of the coarse space.

For the next two calculations use a real splitting of $H$ and the
complex uniformization. Put $v_z=(z,1)^t$ for $z$ in the upper half
plane. The surface has lattice $\Lambda_z=\cO v_z\subset\C^2$, with
$\cO$ acting on the left. Rational endomorphisms commuting with
$\cO$ act on $\C^2$ by scalars, since the complex span of $\cO$ is
$M_2(\C)$. Such a scalar $\lambda$ preserves the rational lattice
$H v_z$ if and only if
\[
                        \lambda v_z=\beta v_z
                   \quad\text{for some }\beta\in H .
\]
If $\beta$ is nonscalar, the nonreal eigenline and its conjugate are
distinct, and $\Q[\beta]$ is imaginary quadratic. This is a CM point.
Conversely at such a point the corresponding field $K$ acts by complex
scalars. A $K$-basis of $H v_z$ is a complex basis of $\C^2$, since
the lattice spans $\C^2$. In that basis the lattice is commensurable
with $\cO_K^2$. Thus the surface is isogenous to the square of a CM
elliptic curve and its rational endomorphism algebra is $M_2(K)$.

At a geometric generic point of $S$ we consequently have
\begin{equation}\label{eq:centralizer}
                      \End_{\cO}^0(A)=\Q ,
\end{equation}
where the superscript $0$ denotes tensoring with $\Q$. Indeed CM
points are algebraic by Shimura reciprocity \cite[\S43.8.2]{Voi}.
To apply these complex calculations to the geometric generic
fiber, embed the algebraic closure of the function field in $\C$.
Homomorphisms of abelian varieties are invariant under extension
of algebraically closed fields. Indeed, each homomorphism is defined
over a finitely generated intermediate field. This field is regular
over the algebraically closed base, so the homomorphism descends
by \cite[I, Corollary 16.4(b)]{Mil}.

The involution $w_2$ comes from a normalizer element $\gamma\in\cO$
of reduced norm $2$ \cite[\S43.2.14]{Voi}. Up to a homothety, the
lattice at $\gamma z$ is $\cO\gamma v_z$. The inclusion
\[
                       \cO\gamma v_z\subset \cO v_z
\]
is $\cO$-linear and has index $4$, since right multiplication on $H$
has determinant the square of the reduced norm. It gives an
$\cO$-linear isogeny of degree $4$ from the surface at $w_2 P$ to
that at $P$. This calculation concerns homomorphisms of abelian
varieties with action. We will forget the polarizations in taking
these isogenies.

\subsection{The residue field calculation}

\begin{lemma}\label{lem:cm}
For $K=K_1$ or $K_2$ the images under $q$ of the CM points of $S$
for $\cO_K$ form a single reduced closed point $D(K)$ of residue
field $K$. Every geometric point above it on the level curve has
surface isogenous to the square of an elliptic curve with CM by $K$.
\end{lemma}
\begin{proof}
The two fundamental discriminants $-19$ and $-43$ are both $5$
modulo $8$ and $2$ modulo $3$. Thus $2$ and $3$ are inert.
The Minkowski bound $(2/\pi)\sqrt{|\disc K|}$ is less than $5$
in both cases. There are no ideals of norm $2$ or $3$, and the
only ideal of norm $4$ is $(2)$. This proves the class number
assertion used in Section~\ref{sec:diagonal}.

We spell out the field calculation because a quadratic image with
an unrelated residue field would give no control of ordinary
reduction. In the notation of Gonz\'alez and Rotger
\cite[Appendix, Proposition 5.6 and Corollary 5.14]{GR} take
$R=\cO_K$, discriminant of the quaternion algebra $6$, level $1$
and $m=2$. The product $D(R)$ of the inert discriminant primes
is $6$, $N(R)=N^*(R)=1$, and $m_r=\gcd(2,\disc K)=1$.
Proposition~5.6 gives four geometric CM points and a free transitive
action of $\langle w_2,w_3\rangle$ on them. The ring class field
is $K$ itself. Since $m/m_r=2$ is neither $1$ nor $6$,
Corollary~5.14(1) gives the full field $K$ for the image under $q$.

Equivalently, the four points are distinguished by their two local
orientations at $2$ and $3$. Complex conjugation changes both
orientations and $w_2$ changes only the first
\cite[discussion after Proposition 5.6 and Lemma 5.10]{GR}.
The quotient retains the orientation at $3$, giving two conjugate
points. Their four lifts exhaust the two geometric fibers of $q$.
The assertion about the surfaces follows from the lattice calculation.
\end{proof}

For example, the four points of discriminant $-19$ in
\eqref{eq:conic} have the following images in the coordinate
$z=X_2/X_0$ \cite[proof of Theorem 3.10]{BG}
\[
 [32:\pm27:\pm13\sqrt{-19}]
     \ \xrightarrow{\ q\ }\ \ \pm\frac{13\sqrt{-19}}{32}.
\]
The sign of $X_1$ disappears. The two remaining values cut out the
quadratic divisor $1024z^2+3211=0$ on the line.

Fix $D_i=D(K_i)$ from now on. We will use the same implication twice.
A $\Q_p$-point of $D(K)$ forces $p$ to split in $K$. Outside the
primes where the closure fails to be finite \'etale with the expected
quadratic algebra, an $\F_p$-point of its reduction forces the same
splitting.

\section{An odd representation from a compact family}\label{sec:odd}

From now on $F=\Q(Y)$ and $s\colon\GalQ\to G_F$ is fixed. We use
covariant Tate modules, write $V_\ell=T_\ell\otimes_{\Z_\ell}\Q_\ell$,
use arithmetic Frobenius, and give the cyclotomic character weight $1$.
We first work at $5$. This prime splits $H$, and both $2$ and $-2$
are nonsquares in $\Q_5$.

\subsection{Descent up to isogeny}

Choose a geometric generic lift of $Y$ to the full level curve, and
let $(A,i)$ be the corresponding pair over $\Fb$. Denote its point on $S$ by
$P$. For $\sigma\in G_F$, choose an $\cO$-linear isogeny
\[
    u_\sigma\colon {}^\sigma A\longrightarrow A,\qquad
    \deg u_\sigma=
    \begin{cases}
      1&\text{if }\sigma P=P,\\
      4&\text{if }\sigma P=w_2P .
    \end{cases}
\]
In the first case the equality of moduli points gives an isomorphism
of pairs. In the second, identify the conjugate pair with the one at
$w_2 P$ and use the lattice inclusion of Section~\ref{sec:conic}.
Thus in both cases
\[
                 u_\sigma\,{}^\sigma(i(a))=i(a)\,u_\sigma
                      \qquad (a\in\cO).
\]
Choose the maps locally constantly, with
$u_\sigma=\id$ on an open subgroup defining the level point and the
surface. Indeed a model over a finite extension has only finitely
many conjugates, and we may choose one map for each conjugate of
the data. All chosen maps are themselves defined over a common
finite extension.

Take a primitive matrix idempotent $e$ in
$\cO\otimes\Z_5\simeq M_2(\Z_5)$. On $V=eV_5(A)$, of dimension two,
put
\[
                   h_\sigma=u_\sigma\circ\sigma .
\]
Here $\sigma$ transports torsion points to the conjugate surface.
The operators are $\Q_5$-linear and continuous in $\sigma$, as is
seen on finite torsion. By \eqref{eq:centralizer} the quasi-isogeny
\begin{equation}\label{eq:cocycle}
        u_\sigma\,{}^\sigma u_\tau\,u_{\sigma\tau}^{-1}
                           = [a(\sigma,\tau)]
\end{equation}
is a nonzero rational scalar. Thus $h_\sigma h_\tau=
a(\sigma,\tau)h_{\sigma\tau}$ and $a$ is a locally constant
two-cocycle for the trivial action. In particular the projective
representation is defined on $G_F$.

\begin{lemma}\label{lem:odd}
The restriction of this projective representation along $s$ has
a continuous odd linear lift $r\colon\GalQ\to\GL_2(\Qb_5)$ over a
finite extension of $\Q_5$. On an open subgroup of $\GalQ$ it agrees
with $h\circ s$.
\end{lemma}
\begin{proof}
We use the form of Tate's lifting theorem given by Ribet
\cite[Theorem 6.3]{Rib} in the descent of $\Q$-curves. For the
\emph{discrete, trivial} module $\Qb^\times$ one has
$H^2(\GalQ,\Qb^\times)=0$. Consequently
\[
       a(s(g),s(g'))=\frac{b(g)b(g')}{b(gg')}
\]
for a locally constant cochain $b\colon\GalQ\to\Qb^\times$.
Normalization gives $b(1)=1$. Its image is finite by compactness.
Fixing an embedding of $\Qb$ into $\Qb_5$, put
$r(g)=b(g)^{-1}h_{s(g)}$. This proves the lifting and coefficient
assertions. The cochain is constant on some open subgroup about $1$.

Let $c$ be a complex conjugation and $\tau=s(c)$. Since $\tau$ has
order two, $\Fb^{\langle\tau\rangle}$ is real closed by the
Artin--Schreier theorem. Equation~\eqref{eq:conic} precludes a point
of $S$ over this field. Thus $\tau P=w_2P$ and $\deg u_\tau=4$.
By \eqref{eq:cocycle},
\[
        u_\tau\,{}^\tau u_\tau=[a(\tau,\tau)],\qquad
                 a(\tau,\tau)^4=4^2 ,
\]
because multiplication by a rational scalar on a surface has degree
its fourth power. In particular
\[
                     h_\tau^2=2\,\id_V
               \qquad\text{or}\qquad h_\tau^2=-2\,\id_V .
\]
Both polynomials $T^2\pm2$ are irreducible over $\Q_5$, as is
already seen modulo $5$. Thus $h_\tau$ has two distinct eigenvalues,
which remain distinct after rescaling. It follows that $r(c)$ is a
nonscalar involution in dimension two. It has
determinant $-1$.
\end{proof}

\subsection{Passing to a level curve along the section}

\begin{proposition}\label{prop:level}
There are a number field $L$, a smooth projective geometrically
connected curve $C/L$ with a finite map $f_C\colon C\to Y_L$,
and an abelian surface $\cA/C$ with $\cO$-action pulled back from
the level curve, with the following properties. The restriction of
$s$ lifts to a birational section $s_L$ on $C$. Put
\[
 M_\ell=s_L^*T_\ell\cA,\qquad
 W_\ell=M_\ell\otimes_{\Z_\ell}\Q_\ell .
\]
Then
\begin{equation}\label{eq:W5}
 W_5\otimes_{\Q_5}\Qb_5\simeq (r|_{G_L})^{\oplus 2}.
\end{equation}
For every finite place $v|p$ of $L$ there is a point $y_v\in C(L_v)$
over $x_p$ such that, writing $A_v=\cA_{y_v}$,
\begin{equation}\label{eq:integral}
             M_\ell|_{G_{L_v}}\simeq T_\ell(A_v)
                 \quad\text{for all }\ell .
\end{equation}
The varieties $A_v$ have good reduction outside a fixed finite set
of places.
\end{proposition}

\begin{proof}
Take a finite extension $F_1/F$ in $\Fb$ over which the generic
level point and its surface are defined and on whose absolute Galois
group $u_\sigma=\id$. The subgroup $s^{-1}(G_{F_1})$ is open.
Choose $L$ with $G_L$ contained in this subgroup and in the open
subgroup of Lemma~\ref{lem:odd} where the cochain is trivial.
Then $s(G_L)$ fixes $F_1L$ and acts as $G_L$ on $\Qb$. This proves
\[
                        F_1L\cap\Qb=L.
\]
The smooth projective model $C$ of $F_1L$ over $L$ is therefore
geometrically connected. The generic level point extends to a map
from $C$ to the proper level curve by the valuative criterion.
The composite to $Y_L$ is finite, and pulling back the universal
family gives $\cA$ everywhere on $C$. Restriction of $s$ has image
in $G_{F_1L}$ and splits the projection to $G_L$.

On $G_L$ the action on $eW_5$ is the action on $eV_5(A)$ via $s$.
The matrix units of $M_2(\Q_5)$ give two isomorphic summands of
$W_5$, proving \eqref{eq:W5}. Local functoriality and
\eqref{eq:point} give $y_v$ and \eqref{eq:integral}.

Spread $C$ and $\cA$ out to a proper curve and an abelian scheme
over that curve over some open of $\Spec\cO_L$. At every place of
this open $y_v$ extends to an integral point by properness.
Pullback along the extension is an abelian scheme over $\cO_{L_v}$.
This one open works for every $\ell$, regardless of how often the
$x_p$ reduce to branch values of $f_C$.
\end{proof}

We may enlarge $L$ at any later point and base change this construction.
In particular all the local identifications continue to hold. The use
of a \emph{birational} section allowed passage to $F_1$ even though
the cover of the coarse line may be ramified.

\subsection{The modularity input}

We record the character argument to specify the normalization of
the modularity theorem. A continuous character of $\GalQ$ over a
finite extension of $\Q_5$, finitely ramified and Hodge--Tate of
weight $j$ at $5$, is a finite order character times $\chi_5^j$,
where $\chi_5$ is cyclotomic. Indeed remove $\chi_5^j$. By
Kronecker--Weber the character factors through
$\prod_p\Z_p^\times$, with the factors coming from inertia.
Away from $5$ each factor has finite image, and only finitely many
contribute. At $5$ the image has Lie dimension at most one.
The weight-zero case of Tate--Sen
\cite[Theorem 2.2.7]{BC} gives finite inertia image there too.
Indeed, restrict to a finite extension of $\Q_5$ containing the
coefficients. A Hodge--Tate character of weight zero gives a
nonzero invariant in the corresponding twist of $\C_5$, whereas
Tate--Sen gives zero invariants for infinite inertia image in this
dimension range.

\begin{proposition}\label{prop:modular}
The lift $r$ is absolutely irreducible, finitely ramified and
potentially semistable at $5$ with weights $0,1$. There is a
normalized cuspidal newform $f$ of weight two such that, after
enlarging $L$, one has
\[
                      r|_{G_L}\simeq \rho_{f,\iota}|_{G_L}
\]
for an embedding $\iota$ of the coefficient field of $f$ into $\Qb_5$.
\end{proposition}
\begin{proof}
At a place of good reduction of $A_v$ away from $5$, its $5$-adic
Tate module is unramified. By Proposition~\ref{prop:level} this gives
finite ramification over $L$, hence over $\Q$ since outside the
ramification of $L/\Q$ the inertia groups agree.
At $v|5$ we can see potential good reduction directly. Pass to a
finite extension over which $A_v$ has semistable reduction
\cite[I, Theorem 17.3]{Mil}. Endomorphisms extend to the N\'eron
model and preserve the torus in the identity component of its special
fiber. If this torus had rank $t>0$, its rational cocharacter space
would be a unital left $H$-module of dimension $t\leq 2$ over $\Q$.
But $H$ is a division algebra of dimension four, so $4\mid t$.
Thus the reduction is good.

By \eqref{eq:W5} and \eqref{eq:integral} two copies of the restricted
representation are the rational Tate module of this surface after
extending coefficients. The crystalline comparison for good reduction
and the Hodge--Tate decomposition give a crystalline representation
with weights $0,0,1,1$ \cite[Theorem 2.2.3 and \S7.1]{BC}.
It follows that $r$ is potentially crystalline, hence potentially
semistable, with weights $0,1$. In particular it is de Rham at $5$,
since this property descends through finite extensions
\cite[Proposition 6.3.8]{BC}.

If $r$ were reducible over $\Qb_5$, its two character constituents
would be defined over a finite coefficient extension. They are de Rham
and their weights are $0$ and $1$. By the character argument, at a
good $v\nmid5$ over an unramified prime for $r$ their Frobenius
eigenvalues have complex absolute values $1$ and $\#k_v$, where
$k_v$ is the residue field. Both must have absolute value
$(\#k_v)^{1/2}$ by \eqref{eq:W5}, \eqref{eq:integral} and the
Weil theorem for $A_v$. This is impossible.

At the prime $5$, Pan \cite[Theorem 1.0.4]{Pan} treats continuous,
odd, irreducible two-dimensional representations of $\GalQ$ with
finite ramification, potential semistability at $5$ and distinct
Hodge--Tate weights, without a residual hypothesis.
The preceding checks and Lemma~\ref{lem:odd} therefore realize $r$
as the representation of a cuspidal eigenform up to twist.

Use the newform normalization
in which the trace at a good arithmetic Frobenius at $p$ is $a_p(f)$
and the determinant is $\varepsilon_f(p)p^{k-1}$ in weight $k$,
with $\varepsilon_f$ the nebentypus. Dualizing a two-dimensional
representation amounts to a determinant twist.
A weight-one form would have finite image and equal weights.
In weight $k\geq 2$ the weights are $0,k-1$
\cite[Theorem 7]{FalHT}. The twisting character is finitely ramified
and Hodge--Tate, since it occurs in the tensor product of $r$ with
the dual newform representation. The difference of weights gives
$k=2$ and the twist has weight zero. It therefore has finite order.
Enlarge $L$ to kill it.
\end{proof}

\section{One abelian variety for all primes}\label{sec:global}

The local surfaces $A_v$ vary with $v$. Modularity allows us to
compare them all to a single abelian variety. We first make the
comparison on Frobenius polynomials, then determine when it holds
on representations, and finally bound the denominators on lattices.

\subsection{All coefficient embeddings}

Let $E=\Q(a_n(f):n\geq 1)$ and $d=[E:\Q]$. By the Eichler--Shimura
construction in weight two \cite[\S3]{Rib}, there is a modular
abelian variety $A_f/\Q$ of dimension $d$, with an action of $E$
up to isogeny, and
\[
 V_\ell(A_f)\otimes_{\Q_\ell}\Qb_\ell
       \simeq\bigoplus_{\lambda:E\hookrightarrow\Qb_\ell}\rho_{f,\lambda}.
\]
Here each summand is two-dimensional and has the Frobenius
normalization of Proposition~\ref{prop:modular}. Set
\[
                B=A_f^2,\qquad g=\dim B=2d,\qquad
                R=\End_{\Qb}^0(B).
\]
Enlarge $L$ one last time to define all geometric endomorphisms of
$B$, possible because the endomorphism group is finitely generated.
In what follows all global representations are restricted to $G_L$.

\begin{lemma}\label{lem:ss}
For every prime $\ell$ there is an isomorphism of $\Q_\ell[G_L]$-modules
\begin{equation}\label{eq:ss}
            V_\ell(B)\simeq (W_\ell^{\ssim})^{\oplus d}.
\end{equation}
Here $\ssim$ denotes semisimplification for $G_L$.
\end{lemma}
\begin{proof}
Fix $\ell$ and take $v|p$ away from $5\ell$, the level of $f$,
and the finitely many bad places of Proposition~\ref{prop:level}.
Put $n_v=[k_v:\F_p]$. If $\alpha_p,\beta_p$ are the roots of
$T^2-a_p(f)T+\varepsilon_f(p)p$, then
\[
                  c_v=\alpha_p^{n_v}+\beta_p^{n_v}\in E .
\]
A Frobenius at $v$ maps to a conjugate of the $n_v$-th power of
Frobenius at $p$ modulo inertia. Therefore
\[
  2\iota(c_v)=\tr(\Frob_v\mid W_5)
             =\tr(\Frob_v\mid V_5(A_v))\in\Z.
\]
The last trace is the trace of Frobenius of a single abelian variety
over $k_v$, so it is also $\tr(\Frob_v\mid W_\ell)$ by
\eqref{eq:integral}. As $\iota$ is injective, $c_v$ itself is rational.
All $d$ embeddings thus give the \emph{same} trace at $v$, and
\[
       \tr(\Frob_v\mid V_\ell(B))=2d c_v
                          =d\,\tr(\Frob_v\mid W_\ell).
\]
Chebotarev density and Brauer--Nesbitt give \eqref{eq:ss} over
$\Q_\ell$, using semisimplicity on the left by Faltings
\cite[Satz 3]{Fal}.
\end{proof}

For later use, \eqref{eq:ss} implies equality of characteristic
polynomials on every element of $G_L$. At \emph{any} finite place
$v|p$ and over any finite extension of $L_v$ where $B$ and $A_v$
have good reduction, we can apply this to a lift of Frobenius with
$\ell\ne p$. By \eqref{eq:integral} and Tate's finite-field theorem
\cite[Theorem 1(c)]{TatF} we get
\begin{equation}\label{eq:red-isog}
                    B_0\ \sim\ (A_{v,0})^d
\end{equation}
over the common residue field. A subscript $0$ denotes reduction
and $\sim$ denotes isogeny. This use of the global comparison at an
individual place requires only equality of characteristic polynomials.

\subsection{The choice of CM field and semisimplicity}

\begin{proposition}\label{prop:cases}
The geometric endomorphism algebra has one of the two forms
\begin{align}
 R\otimes_{\Q}\Qb_5 &\simeq M_g(\Qb_5), \label{eq:small}\\
 R\otimes_{\Q}\Qb_5 &\simeq M_g(\Qb_5)\times M_g(\Qb_5).
                                                        \label{eq:large}
\end{align}
In case \eqref{eq:small} the representations $W_\ell$ are semisimple
for all $\ell$.
\end{proposition}
\begin{proof}
By Faltings \cite[Satz 4]{Fal} and the choice of $L$,
\begin{equation}\label{eq:faltings}
      R\otimes_{\Q}\Qb_\ell
       =\End_{G_L}\bigl(V_\ell(B)\otimes_{\Q_\ell}\Qb_\ell\bigr).
\end{equation}
Commutants commute with extension of scalars, since they are cut
out by linear equations in finite dimension. Semisimple representations
here remain semisimple over the algebraic closure because
their image algebra is finite-dimensional semisimple over a field
of characteristic zero.

At $5$, \eqref{eq:ss} and \eqref{eq:W5} give $g$ copies of the
semisimplification of $r|_{G_L}$. This two-dimensional representation
is either simple or the sum of two characters. In the latter case
the characters are distinct, by the two different Hodge--Tate weights
at a place over $5$. Schur's lemma gives the two displayed algebras.

Assume \eqref{eq:small}. Then $R$ is central simple over $\Q$ of
dimension $g^2$, so the right side of \eqref{eq:faltings} is a single
matrix algebra of size $g$ for every $\ell$. For a semisimple module
over an algebraically closed field the sizes of the matrix blocks
of its commutant are the multiplicities of its distinct simple
constituents. It follows that $V_\ell(B)\otimes\Qb_\ell$ is $g$
copies of a single simple module of dimension two.

On the other hand $H\otimes\Qb_\ell\simeq M_2(\Qb_\ell)$ acts on
$W_\ell\otimes\Qb_\ell$ and commutes with $G_L$, by the global
$\cO$-action on $\cA$. Thus
\[
                  W_\ell\otimes\Qb_\ell\simeq U_\ell^{\oplus 2}
                  \qquad(\dim U_\ell=2).
\]
By \eqref{eq:ss} every constituent of $U_\ell$ is the simple
two-dimensional module just found. This leaves room for exactly
one constituent. Hence $U_\ell$ is simple and $W_\ell$ is semisimple,
also over $\Q_\ell$. This argument includes the primes dividing $6$.
\end{proof}

Since $\dim_\Q Z(R)\leq 2$, at most one of $K_1,K_2$ embeds in
$Z(R)$. Make the choice
\begin{equation}\label{eq:choice}
        K\in\{K_1,K_2\},\qquad K\not\hookrightarrow Z(R),
        \qquad D=D(K).
\end{equation}
Throughout, embeddings of rings and fields preserve the identity.
We keep this choice of $K$ and $D$ for both avoidance arguments.

\begin{corollary}\label{cor:case}
If, after finite local extension at even one place, $B$ has good
reduction geometrically isogenous to a power of an ordinary elliptic
curve with geometric endomorphism algebra $K$, then
\eqref{eq:small} holds and
\begin{equation}\label{eq:actual}
              V_\ell(B)\simeq W_\ell^{\oplus d}
                           \quad\text{for every }\ell .
\end{equation}
\end{corollary}
\begin{proof}
Specialization injects $R$ into $\End^0_{\bar k_v}(B_0)\simeq M_g(K)$.
Indeed endomorphisms extend over good reduction and act faithfully
on a prime-to-$p$ Tate module, unchanged by specialization.
In case \eqref{eq:large} this injection would be an isomorphism by
dimension $2g^2$, contrary to \eqref{eq:choice}. Now use
Proposition~\ref{prop:cases} in Lemma~\ref{lem:ss}.
\end{proof}

\subsection{A uniform bound on the change of lattice}

\begin{lemma}\label{lem:lattice}
Let $B$ be an abelian variety over a number field $L$. There is an
integer $b>0$, depending only on $B/L$, such that for every prime
$\ell$ and every $G_L$-stable full lattice $\Lambda\subset V_\ell(B)$
there is a $G_L$-equivariant injection $j\colon\Lambda\to T_\ell(B)$
with
\[
                   bT_\ell(B)\subseteq j(\Lambda).
\]
\end{lemma}
\begin{proof}
By homothety we can suppose $T_\ell(B)\subseteq\Lambda$.
The finite subgroup
\[
        \Lambda/T_\ell(B)\ \subset\
        V_\ell(B)/T_\ell(B)=B[\ell^\infty](\Qb)
\]
is defined over $L$. Let $\phi\colon B\to B'$ be the corresponding
quotient isogeny. Under $V_\ell(\phi)$ the lattice $\Lambda$ maps
onto $T_\ell(B')$, since
\[
   V_\ell(\phi)^{-1}T_\ell(B')/T_\ell(B)
      =\ker\bigl(B[\ell^\infty]\longrightarrow B'[\ell^\infty]\bigr)
      =\Lambda/T_\ell(B)
\]
on geometric points.

By Faltings' finiteness theorem for an isogeny class over a number
field \cite[Chapter IV, Finiteness I]{Mil}, there are only finitely
many possibilities for $B'$ up to $L$-isomorphism. Fix for each
representative an $L$-isogeny back to $B$, and take for $b$ the
product of their degrees. Each such isogeny has image on Tate modules
containing its degree times $T_\ell(B)$, by factoring multiplication
by the degree through the isogeny. Composition gives $j$, including
the initial homothety.
\end{proof}

In case \eqref{eq:small} transport $M_\ell^{\oplus d}$ into $V_\ell(B)$
by \eqref{eq:actual}. We obtain maps
\begin{equation}\label{eq:lattice}
  j_\ell\colon M_\ell^{\oplus d}\lhook\joinrel\longrightarrow T_\ell(B),
             \qquad bT_\ell(B)\subseteq\operatorname{im}j_\ell
\end{equation}
with one integer $b$ for all primes. The maps may be chosen
independently. It is Frobenius that will identify the centers
uniformly when these maps are used at a place of good reduction.

\section{A bounded order in the center of a reduction}\label{sec:orders}

For an abelian variety $B_0$ over a finite field $k$ put
\[
   \mathcal Z(B_0)=
        \End_{\bar k}(B_0)\cap Z(\End^0_{\bar k}(B_0)).
\]
An isogeny identifies rational centers. For the argument with infinitely
many primes we need an integral statement about $\mathcal Z(B_0)$.
We first prove the relevant finiteness result independently of
the Shimura curve. For an imaginary quadratic $K$ an order of
conductor $c$ is $\Z+c\cO_K$, so containment of $\Z+m\cO_K$ in
that order means $c\mid m$.

\begin{proposition}\label{prop:bounded}
Let $B/L$ be an abelian variety over a number field, $K$ an imaginary
quadratic field and $m$ a positive integer. Suppose that at infinitely
many finite places of good reduction there is a unital embedding
\[
          \Z+m\cO_K\lhook\joinrel\longrightarrow \mathcal Z(B_0).
\]
Then $K$ embeds in $Z(\End^0_{\bar L}(B))$.
\end{proposition}

\begin{proof}
Pass to a finite extension of $L$ defining all geometric endomorphisms,
and choose a $\Z$-basis $e_1,\ldots,e_h$ of $\End_{\bar L}(B)$.
Fix a very ample line bundle $\cL$ over $L$ with polarization
$\lambda\colon B\to B^\vee$. Over a nonempty open
$U\subset\Spec\cO_L$ we have an abelian scheme $\cB$ with these
endomorphisms and a relatively very ample extension of $\cL$.
All but finitely many of the places under consideration remain.

Write $\cO_K=\Z[\theta]$, let $P(T)$ be the minimal polynomial of
$m\theta$, and put $N=m^2 N_{K/\Q}(\theta)>0$. At each selected
geometric special fiber the image $u$ of $m\theta$ satisfies
\begin{equation}\label{eq:conditions}
   P(u)=0,\qquad ue_i=e_i u\quad (1\le i\le h),\qquad
                    u^\vee\lambda u=N\lambda .
\end{equation}
Here and below an integer in an endomorphism ring acts by multiplication.
For the last identity, let $\dagger$ be the Rosati involution
attached to the special fiber of $\lambda$. It preserves the center.
Tensor the unital embedding with $\Q$ and project to any field
factor of the center. The resulting map from $K$ sends $1$ to $1$,
so it is injective. Thus over $\mathbb R$ the center is a product of copies
of $\C$, on each of which $K$ acts through a complex embedding.

Positivity of the Rosati trace form \cite[I, Theorem 14.3]{Mil}
forces $\dagger$ to preserve each factor. Indeed, a primitive
idempotent moved to a different factor would have zero product with
its adjoint. On a complex factor the identity would give negative
trace for the product of $i$ with its adjoint. Hence $\dagger$ acts
by complex conjugation on every factor and induces the nontrivial
automorphism of the embedded $K$. This gives $u^\dagger u=N$
and proves \eqref{eq:conditions}.

We detail why these equations can be tested in a \emph{single}
scheme of finite type over $U$. Use the embedding of $\cB\times_U\cB$
given by $\cL\boxtimes\cL$. On the graph of $u$ the induced bundle is
$\cL\otimes u^*\cL$. The last equation of \eqref{eq:conditions}
says that $u^*\cL$ is algebraically equivalent to $\cL^{\otimes N}$,
since the kernel of the map from line bundles to polarization
homomorphisms is $\operatorname{Pic}^0$. Thus the graph Hilbert
polynomial is
\begin{equation}\label{eq:hilbert}
        n\longmapsto (1+N)^{\dim B}\chi(B,\cL)\,n^{\dim B}
\end{equation}
by Riemann--Roch on abelian varieties and constancy of $\chi$ in
the family.

The relative Hilbert scheme for \eqref{eq:hilbert} is projective
over $U$. Its open locus of graphs carries a universal morphism
\cite[arXiv version, Theorems 5.1 and 6.6]{Nit}. Require that this
morphism send zero to zero and preserve addition. Impose also \eqref{eq:conditions}, taking
the dual after imposing the homomorphism condition. These are closed
conditions. For example preservation of addition compares two maps
from $\cB\times_U\cB$ to $\cB$ after base change to the parameter
scheme. Their equality is the pullback of the diagonal of the
separated relative scheme of morphisms. The same construction
works for the equality of maps to $\cB^\vee$. This gives the required
finite-type scheme.

Its image in $U$ is constructible by Chevalley's theorem. An infinite
constructible subset of an integral noetherian curve contains the
generic point. The nonempty generic fiber therefore has a point
over $\bar L$. Its endomorphism commutes with the basis $e_i$,
hence is central in the entire geometric algebra. The irreducibility
of $P$ now embeds $\Q[T]/(P)=K$ in that center.
\end{proof}

There are two distinct roles for centrality. It bounds the degree
of the graph through Rosati, and it supplies the commutation
equations with the fixed geometric endomorphisms. Without the latter
equations the generic solution would only produce a quadratic
subfield of the endomorphism algebra.

\subsection{Ordinary powers and transport of the order}

Suppose $T_0$ over a finite field of characteristic $p$ is
geometrically isogenous to $E_0^g$, where $E_0$ is an ordinary
elliptic curve with geometric endomorphism algebra $K$.
Enlarge the finite field to $k$ so that the curve, its endomorphisms
and the isogeny are defined. Then
\begin{equation}\label{eq:frobcenter}
       \End^0_{\bar k}(T_0)\simeq M_g(K),\qquad
       Z(\End^0_{\bar k}(T_0))=\Q[\pi],
\end{equation}
where $\pi$ is the $\#k$-power Frobenius of $T_0$.
In fact $\pi$ corresponds to the scalar matrix of the Frobenius
of $E_0$. Its two Newton slopes are $0,1$, so it is nonrational
and generates $K$. The same holds after every further finite
residue extension. Moreover
\begin{equation}\label{eq:pmax}
                \Z_p[\pi]=\cO_K\otimes\Z_p .
\end{equation}
Indeed the elliptic trace $t$ is prime to $p$ by ordinarity,
and $\disc\Z[\pi]=t^2-4\#k$ is a $p$-adic unit.

\begin{lemma}\label{lem:transport}
Let $T_0,B_0$ over $k$ be isogenous to $E_0^g$ as above over $k$.
Identify both rational centers with $K$ by Frobenius.
Suppose $a\cO_K\subseteq\mathcal Z(T_0)$ and for every $\ell\ne p$
there is a Frobenius-equivariant injection
\[
        j_\ell\colon T_\ell(T_0)\lhook\joinrel\longrightarrow
        T_\ell(B_0),\qquad bT_\ell(B_0)\subseteq\operatorname{im}j_\ell
\]
for positive integers $a,b$ independent of $\ell$.
Then $ab\cO_K\subseteq\mathcal Z(B_0)$.
\end{lemma}
\begin{proof}
The isogenies over $k$ identify the Frobenius elements on the two
sides. By \eqref{eq:frobcenter}, each element of $K$ is a rational
polynomial in this element. Hence \emph{every} $j_\ell$ after
rationalization intertwines the two $K$-actions, even if the maps
come from unrelated choices of lattices. For $\eta\in\cO_K$ we obtain
\[
 (ab\eta)T_\ell(B_0)
     \subseteq (a\eta)j_\ell T_\ell(T_0)
     =j_\ell\bigl((a\eta)T_\ell(T_0)\bigr)
     \subseteq T_\ell(B_0).
\]
By Tate's integral theorem \cite[Main Theorem]{TatF}, this puts
$ab\eta$ in $\End_k(B_0)\otimes\Z_\ell$ for all $\ell\ne p$.
Indeed the integral action commutes with Frobenius, and the rational
action is faithful. At $\ell=p$ the same inclusion follows from
\eqref{eq:pmax}, since $\pi$ is an actual endomorphism. Intersecting
the local lattices inside the rational endomorphism algebra gives
the assertion.
\end{proof}

\section{Avoidance after reduction}\label{sec:reduce}

\subsection{The split-prime CM calculation}

We give the split-prime CM argument in a form that also records
the extra information available when the generic fiber itself has CM.

\begin{lemma}\label{lem:split}
Let $P$ be an elliptic curve with geometric CM by $K$ over a finite
extension of $\Q_p$, where $p$ splits in $K$. After finite extension
$P$ has good ordinary reduction with geometric endomorphism algebra
$K$. Its $p$-divisible group over the ring of integers is the product,
up to isogeny, of a multiplicative and an \'etale group, each of
height one.
\end{lemma}
\begin{proof}
One may replace $P$ by an isogenous curve with endomorphism ring
$\cO_K$ and extend the field to define the isogeny and endomorphisms.
Indeed in the complex lattice description one enlarges a CM lattice
$\Lambda$ to $\cO_K\Lambda$. The finite kernel descends to the
algebraic closure of the field of definition, and all the data are
defined over a finite extension. This argument may be made over
a finitely generated field of definition embedded in $\C$.
Good reduction is invariant under isogeny by the
N\'eron--Ogg--Shafarevich criterion, and an isogeny between good
models induces an isogeny of $p$-divisible groups.

After finite extension we have semistable reduction
\cite[I, Theorem 17.3]{Mil}. A toric special
fiber would give a unital map from $K$ to the rational endomorphisms
of a one-dimensional torus, namely $\Q$, by extension to the
N\'eron model. Thus reduction is good. The two idempotents of
$\cO_K\otimes\Z_p=\Z_p\times\Z_p$ now decompose the $p$-divisible
group over the ring of integers. Both factors have height one,
as seen on the Tate module, which has rational rank one over
$K\otimes\Q_p$ by the CM lattice description. Their dimensions
sum to one. The dimension-zero factor is \'etale, and the other is
of multiplicative type by Cartier duality. This proves ordinarity.
The geometric rational endomorphism algebra of an ordinary elliptic
curve over a finite field is imaginary quadratic, so specialization
identifies it with $K$.
\end{proof}

\subsection{Specializing the finite CM fiber}

\begin{proposition}\label{prop:modp}
For the choice \eqref{eq:choice}, $\bar x_p\notin\bar D(\F_p)$
for all but finitely many $p$.
\end{proposition}
\begin{proof}
We make all exclusions of primes arising from the geometry at once.
Spread out the finite map $f_C$, the proper curve $C$, the abelian
scheme $\cA$ and the finite divisor $D$ away from finitely many primes.
Require also good reduction of $B$ and that the closure of $D$
be the corresponding open of $\Spec\cO_K$.

Consider the finite set of geometric points in
$f_C^{-1}(D_L)$ in characteristic zero. Over an auxiliary number
field they are rational, and each surface there is isogenous to
a square of a CM elliptic curve by Lemma~\ref{lem:cm}. Define the
curves, isogenies and the geometric endomorphisms of these surfaces
over a common finite extension. Their rational endomorphism algebras
are $M_2(K)$. There is a \emph{single} integer $a>0$ such that the
central $a\cO_K$ acts by actual endomorphisms on all of them.
To obtain it, clear the denominators of a basis at the finitely
many points.

After dropping finitely many more rational primes, the points extend
to sections and the curves, isogenies and actions extend over the
base of the auxiliary field. Every geometric point above the reduced
divisor in any remaining fiber lies on one of these sections.
Indeed the complement of their union in the finite inverse image
has constructible image missing the generic point, hence has image
at only finitely many primes. This argument uses the support of the
inverse image and allows ramification. The auxiliary field here is
only for describing the geometric fibers. The lattices in
\eqref{eq:lattice} are still compared over $L$.

Suppose that at a remaining prime $\bar x_p\in\bar D(\F_p)$.
Then $p$ splits in $K$. Choose $v|p$ of $L$. The point $y_v$
extends by properness, and its reduction lies above $\bar x_p$.
Thus $A_{v,0}$ over the algebraic closure of the residue field is
one of the CM reductions just described. By Lemma~\ref{lem:split}
it is isogenous to the square of an ordinary elliptic curve with
endomorphism algebra $K$. The specialization map on the corresponding
CM surface gives an injection
\[
                     M_2(K)\ \lhook\joinrel\longrightarrow\
                     \End^0_{\bar k_v}(A_{v,0})\simeq M_2(K).
\]
It is an isomorphism by dimension. In particular the specialized
action of $a\cO_K$ remains central. On the $d$-fold power it acts
diagonally, so
\begin{equation}\label{eq:sourceorder}
             a\cO_K\subseteq\mathcal Z((A_{v,0})^d).
\end{equation}

By \eqref{eq:red-isog} the reduction of $B$ has the same ordinary
isogeny type. If there is even one such prime, Corollary~\ref{cor:case}
therefore puts us in case \eqref{eq:small}. Fix the integer $b$ of
\eqref{eq:lattice}. For every $\ell\ne p$ specialize that injection
using \eqref{eq:integral} and good reduction on both sides. It becomes
a Frobenius-equivariant injection
\[
             T_\ell((A_{v,0})^d)\lhook\joinrel\longrightarrow T_\ell(B_0)
\]
with cokernel killed by $b$.

Pass to a finite residue extension defining the isogenies of the
two reductions to a common ordinary elliptic power. The maps still
commute with Frobenius, now raised to the extension degree. The
identification of centers by Frobenius carries $\cO_K$ to $\cO_K$,
independently of the choice of CM embedding in \eqref{eq:sourceorder}.
Lemma~\ref{lem:transport} gives
\[
                  \Z+ab\cO_K\subseteq\mathcal Z(B_0).
\]
This inclusion preserves the identity, since the two centers
were identified by an isogeny and the order contains the identity
of the rational center. The integer $a$ came from a fixed finite
fiber in characteristic zero and $b$ from a fixed isogeny class over $L$. Neither depends on
$p$. Infinitely many such $p$ would therefore give
$K\hookrightarrow Z(R)$ by Proposition~\ref{prop:bounded}, contrary
to \eqref{eq:choice}.
\end{proof}

\section{Avoidance at every completion}\label{sec:exact}

A point $x_p$ on $D$ at just one prime would leave the local
Kummer class at that prime without the evaluation used in
Lemma~\ref{lem:kummer}. The finiteness argument of the preceding
section allows finitely many exceptions. We now use the additional
information that equality in characteristic zero would give at the
exceptional prime itself.

\subsection{Lifting special-fiber endomorphisms}

\begin{lemma}\label{lem:lift}
Let $M/\Q_p$ be finite, let $T/M$ be an abelian variety with good ordinary reduction
$T_0/k$, and write $\mathcal T$ for its abelian scheme over $\cO_M$.
Suppose the connected--\'etale sequence of
$\Gr=\mathcal T[p^\infty]$ splits up to isogeny over $\cO_M$.
Then specialization induces an isomorphism
\[
                 \End_{\bar M}^0(T)\xrightarrow{\ \sim\ }
                 \End_{\bar k}^0(T_0).
\]
\end{lemma}
\begin{proof}
Injectivity follows by prime-to-$p$ specialization. Fix an integral
geometric endomorphism $u_0$ of $T_0$ and extend $M$ by a finite
unramified extension defining $u_0$ on the residue field. We
continue to denote the fields by $M,k$.

By ordinarity the connected part $\Gr^\circ$ is of multiplicative
type and the quotient $\Gr^{\mathrm{et}}$ is \'etale. Indeed on the
special fiber the dual of the connected part is \'etale, and
\'etaleness lifts level by level. The assumed splitting gives
\[
             \Gr\simeq \Gr^\circ\oplus\Gr^{\mathrm{et}}
         \quad\text{in the category with }p\text{ inverted}.
\]
On the special fiber there are no maps up to isogeny in either
direction between the two factors, by their slopes $1$ and $0$.
Consequently the action of $u_0$ on $\Gr_k$ is diagonal in the
reduction of this splitting.

Each diagonal block lifts over $\cO_M$. For the \'etale block
this follows from the equivalence of finite \'etale schemes over a
henselian local ring and its residue field, applied compatibly at
every level. For the multiplicative block apply the same argument to
the Cartier dual. Conjugating back gives an element of
$\End_{\cO_M}(\Gr)[1/p]$ whose special fiber is the action of $u_0$.
Clear a power $p^n$ to obtain an actual endomorphism of $\Gr$
reducing to the action of $p^n u_0$. Equality after clearing
denominators is integral because homomorphisms of $p$-divisible
groups have no $p$-torsion.

We now have both an endomorphism $p^n u_0$ of the abelian special
fiber and a lift of its action on the $p$-divisible group. By
Serre--Tate full faithfulness \cite[Theorem 1.2.1]{Kat} these data
give a unique lift of $p^n u_0$ over each
$\cO_M/\mathfrak m^r$, where $\mathfrak m$ is the maximal ideal of
$\cO_M$. These lifts are compatible by uniqueness.

To pass to $\cO_M$, use the relative endomorphism scheme of
$\mathcal T$ as in Section~\ref{sec:orders}. The projectivity
hypothesis in the graph construction \cite[Theorem 6.6]{Nit}
holds here. Indeed, the closure of an effective very ample divisor
on $T$ is Cartier by regularity. On the special fiber it is effective
and its line bundle has the same positive Euler characteristic as
on $T$. Its associated map to the dual is therefore an isogeny,
so the divisor is ample \cite[I, Theorem 11.1 and Proposition 8.1]{Mil}.
This gives a relatively ample line bundle.

Choose an affine open $\Spec A$ of the endomorphism scheme containing
the special point $p^n u_0$. All the lifts factor through this open, since each
$\Spec(\cO_M/\mathfrak m^r)$ has a single point. The compatible
ring maps give
\[
                 A\longrightarrow
                \varprojlim_r\cO_M/\mathfrak m^r=\cO_M .
\]
This is an actual endomorphism of $\mathcal T$ lifting $p^n u_0$.
Dividing its generic fiber by $p^n$ gives the required preimage.
\end{proof}

\subsection{Using the prime of the completion}

\begin{proposition}\label{prop:exact}
For the choice \eqref{eq:choice}, $x_p\notin D(\Q_p)$ for every $p$.
\end{proposition}
\begin{proof}
Suppose $x_p\in D(\Q_p)$. Then $p$ splits in $K$. Take $v|p$ in $L$.
This time $y_v$ is in the CM fiber in characteristic zero. Hence
$A_v$ is geometrically isogenous to the square of an elliptic
curve with CM by $K$. Over a finite extension $M/L_v$ we can define
this isogeny and the CM action and obtain good ordinary reduction
by Lemma~\ref{lem:split}.

\smallskip
\noindent\emph{First use an auxiliary prime $\ell\ne p$.}
The inertia of $M$ acts trivially on $W_\ell$ by \eqref{eq:integral}.
It therefore acts trivially on each global subquotient of $W_\ell$
and hence on $V_\ell(B)$ by \eqref{eq:ss}. The
N\'eron--Ogg--Shafarevich criterion gives good reduction of $B$ over
$M$. Now \eqref{eq:red-isog} shows that $B_0$ is geometrically
isogenous to an ordinary elliptic power with
\begin{equation}\label{eq:full}
                       \End^0_{\bar k}(B_0)\simeq M_g(K),
\end{equation}
where $k$ is the residue field of $M$. Thus Corollary~\ref{cor:case}
applies. In particular $\dim_\Q R=g^2$ and \eqref{eq:actual} holds
for \emph{all} primes.

\smallskip
\noindent\emph{Now use $\ell=p$.}
Restricting \eqref{eq:actual} to $G_M$ and applying \eqref{eq:integral}
gives
\begin{equation}\label{eq:localp}
                V_p(B)|_{G_M}\simeq V_p(A_v^d)|_{G_M}.
\end{equation}
In particular the isomorphism retains the extension between
the two ordinary parts. This is why we used an auxiliary prime
first. The reduction forced \eqref{eq:small}, which removed the
global semisimplification before restriction at $p$.

Tate's full faithfulness theorem for $p$-divisible groups
\cite[Theorem 4 and Corollary 1]{TatP} applies over the complete
discrete valuation ring $\cO_M$ of mixed characteristic with perfect
residue field. It identifies \eqref{eq:localp} with an isomorphism
of the $p$-divisible groups of the two good models up to isogeny.
Indeed multiples by powers of $p$ carry the lattices into one
another, and the corresponding maps of generic fibers extend
uniquely. The group on the right is a direct sum of multiplicative
and \'etale groups up to isogeny by Lemma~\ref{lem:split}. The
connected--\'etale sequence is functorial for these isogenies, so
the sequence for $B$ splits up to isogeny as well.

Apply Lemma~\ref{lem:lift} and \eqref{eq:full}. Since extending
algebraically closed fields does not change geometric endomorphisms,
\[
                     \dim_\Q R=\dim_\Q M_g(K)=2g^2.
\]
This contradicts $\dim_\Q R=g^2$.
\end{proof}

The two uses of Tate's theorems have different outputs. At
$\ell\ne p$ the isogeny is over a finite residue field. At $p$ the
comparison over $\cO_M$ is of $p$-divisible groups, and the
special-fiber endomorphisms in Lemma~\ref{lem:lift} provide the
algebraic maps to which Serre--Tate theory applies.

\begin{proof}[Conclusion of the proof]
The choice \eqref{eq:choice} was made once for the original section.
Propositions~\ref{prop:modp} and \ref{prop:exact} prove
Theorem~\ref{thm:avoid} for that choice. Thus the local points
belong to the adelic points at the finite places of $Y\setminus D$.
Lemma~\ref{lem:kummer} makes them diagonal, and
Section~\ref{sec:diagonal} recovers the invariant valuation on the
algebraic closure of the function field. This proves
Theorem~\ref{thm:main}.
\end{proof}

\phantomsection


\addcontentsline{toc}{section}{References}
\begin{thebibliography}{Tat67}
\setlength{\itemsep}{4pt}

\bibitem[BG08]{BG}
S.~Baba and H.~Granath,
\href{https://doi.org/10.4153/CJM-2008-033-7}{Genus 2 curves with
quaternionic multiplication},
\emph{Canad. J. Math.} \textbf{60} (2008), 734--757.

\bibitem[Bre24]{Bre}
G.~Bresciani,
\href{https://doi.org/10.1007/s00222-023-01220-6}{On the birational
section conjecture with strong birationality assumptions},
\emph{Invent. Math.} \textbf{235} (2024), 129--150.
\arx{2108.13397}.

\bibitem[BC09]{BC}
O.~Brinon and B.~Conrad,
\href{https://math.stanford.edu/~conrad/papers/notes.pdf}{\emph{CMI
summer school notes on $p$-adic Hodge theory}}, preliminary
version, 2009.

\bibitem[Fal83]{Fal}
G.~Faltings,
\href{https://doi.org/10.1007/BF01388432}{Endlichkeitss\"atze f\"ur
abelsche Variet\"aten \"uber Zahlk\"orpern},
\emph{Invent. Math.} \textbf{73} (1983), 349--366.
\href{https://doi.org/10.1007/BF01388572}{Erratum},
\emph{ibid.} \textbf{75} (1984), 381.

\bibitem[Fal87]{FalHT}
G.~Faltings,
\href{https://doi.org/10.1007/BF01458064}{Hodge--Tate structures
and modular forms}, \emph{Math. Ann.} \textbf{278} (1987), 133--149.

\bibitem[GR06]{GR}
J.~Gonz\'alez and V.~Rotger,
\href{https://doi.org/10.2969/jmsj/1179759530}{Non-elliptic Shimura
curves of genus one}, \emph{J. Math. Soc. Japan} \textbf{58} (2006),
927--948. \arx{math/0612732}.

\bibitem[Hos14]{Hos}
Y.~Hoshi,
\href{https://doi.org/10.1017/CBO9781107297524.006}{Conditional
results on the birational section conjecture over small number fields},
in \emph{Automorphic Forms and Galois Representations}, vol.~1,
Cambridge University Press, 2014, 187--230.
\href{https://www.maths.dur.ac.uk/events/Meetings/LMS/2011/GRAF11/papers/hoshi.pdf}{Author's version}.

\bibitem[Kat81]{Kat}
N.~M.~Katz,
\href{https://web.math.princeton.edu/~nmk/old/serretatelocmod.pdf}{Serre--Tate
local moduli}, in \emph{Surfaces alg\'ebriques},
Lecture Notes in Math. \textbf{868}, Springer, 1981, 138--202.

\bibitem[Koe05]{Koe}
J.~Koenigsmann,
\href{https://doi.org/10.1515/crll.2005.2005.588.221}{On the
\lq Section Conjecture\rq{} in anabelian geometry},
\emph{J. Reine Angew. Math.} \textbf{588} (2005), 221--235.
\arx{math/0305226}.

\bibitem[Mas12]{Mas}
M.~Masdeu,
\href{https://doi.org/10.1112/S0010437X12000206}{CM cycles on Shimura
curves, and $p$-adic $L$-functions},
\emph{Compos. Math.} \textbf{148} (2012), 1003--1032.
\arx{1110.6465}.

\bibitem[Mil08]{Mil}
J.~S.~Milne, \href{https://www.jmilne.org/math/CourseNotes/AV.pdf}{\emph{Abelian
varieties}}, course notes, version 2.0, 2008.

\bibitem[Nit05]{Nit}
N.~Nitsure, Construction of Hilbert and Quot schemes,
in \emph{Fundamental Algebraic Geometry}, Math. Surveys Monogr.
\textbf{123}, American Mathematical Society, 2005, 105--137.
\arx{math/0504590}.

\bibitem[Pan22]{Pan}
L.~Pan,
\href{https://doi.org/10.1090/jams/991}{The Fontaine--Mazur
conjecture in the residually reducible case},
\emph{J. Amer. Math. Soc.} \textbf{35} (2022), 1031--1169.
\arx{1901.07166}.

\bibitem[Rib92]{Rib}
K.~A.~Ribet, Abelian varieties over $\Q$ and modular forms,
in \emph{Algebra and Topology 1992}, Korea Advanced Institute of
Science and Technology, Taej\u on, 1992, 53--79.
\arx{alg-geom/9208002}.

\bibitem[Ste26]{Ste}
B.~Steklov, A $\GL_2$-characterization of the birational section
conjecture over $\Q$, preprint, 2026. \arx{2612.15698}.

\bibitem[Sti15]{Sti}
J.~Stix,
\href{https://doi.org/10.1007/s00222-014-0514-3}{On the birational
section conjecture with local conditions},
\emph{Invent. Math.} \textbf{199} (2015), 239--265.
\arx{1203.3236}.

\bibitem[Tat66]{TatF}
J.~Tate,
\href{https://doi.org/10.1007/BF01404549}{Endomorphisms of abelian
varieties over finite fields}, \emph{Invent. Math.} \textbf{2}
(1966), 134--144.

\bibitem[Tat67]{TatP}
J.~T.~Tate,
\href{https://www.math.purdue.edu/~tongliu/teaching/598/p-divisible.pdf}{$p$-Divisible
groups}, in \emph{Proceedings of a Conference on Local Fields}
(Driebergen, 1966), Springer, 1967, 158--183.

\bibitem[Voi18]{Voi}
J.~Voight, \href{https://jvoight.github.io/quat/quat-book-v0.9.14.pdf}{\emph{Quaternion
algebras}}, version 0.9.14, 2018.

\end{thebibliography}
\end{document}